\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.1in,textheight=9.07in,centering,headsep=17pt]{geometry}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,pdftitle={An effective subspace theorem in positive characteristic}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\FF}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cO}{\mathcal O}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Qrat}{\mathbb Q}

\newcommand{\eps}{\varepsilon}

\title[An effective subspace theorem in positive characteristic]{An effective subspace theorem in positive characteristic and the rationality of irrationality exponents}
\author{Jason Bell}
\thanks{The author is grateful to NSERC and OpenAI for providing support.}
\address{Department of Pure Mathematics\\ University of Waterloo \\ Waterloo, ON, Canada, NGL 3G1}
\date{22 December 2026}
\subjclass[2020]{11J61, 11J68, 11J70, 11R58}
\begin{document}
\begin{abstract}
We give an effective analogue of Schmidt's subspace theorem
for finitely generated fields of positive characteristic.
In our formulation, the exceptional hyperplanes arise from
linear images of finitely many Frobenius orbits, with the
power of Frobenius governed by the height of the point under
consideration. As a consequence, we show that the irrationality
exponent of an algebraic irrational Laurent series over a
finite field is rational, answering a question of Thakur.
In conjunction with earlier work of Thakur and Schmidt, this
shows that, over any finite field, the spectrum of irrationality
exponents of algebraic irrational Laurent series is precisely
$\Qrat\cap[2,\infty)$.
\end{abstract}
\maketitle

\section{Introduction}

One of the most important results in Diophantine approximation is
Schmidt's subspace theorem \cite{SchmidtSST}, which was obtained in the
early 1970s as a higher-dimensional generalization of Roth's theorem
on rational approximation to algebraic numbers. The theorem has
since found applications in numerous areas of mathematics, some of
which are rather far removed from the problem of approximating
algebraic numbers by rational numbers. Among the most important
applications are results concerning linear
equations in elements of finitely generated multiplicative groups, which have had numerous
applications in number theory. We mention also the striking application of the
subspace theorem by Adamczewski and Bugeaud
\cite{AdamczewskiBugeaud} to the study of the complexity of the
expansions of algebraic numbers in integer bases.

We recall the $p$-adic version of the subspace theorem over the
rationals due to Schlickewei \cite{Schlickewei}. Let $S$ be a finite
set of places of $\Qrat$ containing the infinite place and, for
each $v\in S$, let $L_{v,1},\ldots,L_{v,n}$ be linearly independent
linear forms in $n$ variables with coefficients in
$\overline{\mathbb Q_v}$ that are algebraic over $\Qrat$.
Then for each $\eps>0$ the set of nonzero points $x\in\Z^n$
satisfying
\begin{equation}\label{classical}
 \prod_{v\in S}\prod_{i=1}^n |L_{v,i}(x)|_v
 <\|x\|_\infty^{-\eps}
\end{equation}
is contained in a finite union of proper $\Qrat$-linear subspaces
of $\Qrat^n$. Here $\|x\|_\infty=\max_i|x_i|$.

It is sometimes convenient to work with a projective formulation of the
subspace theorem. Here we let $K$ be a global field, let $M_K$ denote
its set of places, and take absolute values normalized so that
the product formula holds. Given a nonzero vector $x\in K^n$,
we let $\|x\|_v=\max_i|x_i|_v$ and write
\[
 H(x)=\prod_{v\in M_K}\|x\|_v
\]
for the multiplicative projective height of $x$. We write
$\|L\|_v$ for the maximum of the absolute values of the
coefficients of a linear form $L$. The projective inequality
of interest is
\begin{equation}\label{ineq}
 \prod_{v\in S}\prod_{i=1}^n
 \frac{|L_{v,i}(x)|_v}{\|L_{v,i}\|_v\|x\|_v}
 < H(x)^{-n-\eps}.
\end{equation}
For $K=\Qrat$, taking primitive integer representatives gives
\eqref{classical}, up to a fixed multiplicative constant on the
right-hand side, which can be dealt with by decreasing $\eps$
and discarding points of bounded projective height. In this
setting, we may take $\|\cdot\|_v$ to be the maximum of the
individual normalized absolute values, also at complex places.

The subspace theorem over number fields asserts that the
solutions to \eqref{ineq} are contained in a finite union of
proper linear subspaces. For the purposes of this paper, it is
useful to express the conclusion in a slightly different (but
equivalent) form: there exist a positive integer $m$, a matrix
$M\in\operatorname{Mat}_{n\times m}(K)$, and a finite set
$\mathcal U\subseteq K^m$ such that if $x$ satisfies
\eqref{ineq}, then
\begin{equation}\label{classicalmatrix}
 x^{\mathsf T}Mu=0
\end{equation}
for some $u\in\mathcal U$ with $Mu\ne 0$.

Here we give a version in the spirit above for fields of positive characteristic. We note that there are versions of the subspace theorem for function
fields of characteristic zero, which are closely related to
the second main theorem in Nevanlinna theory (see, for example,
Wang \cite{Wang}). The situation in positive characteristic,
however, is markedly different. Indeed, the failure of the
analogue of Roth's theorem in positive characteristic was
already implicit in work of Mahler \cite{Mahler},
several years before Roth proved his theorem.

To see this, let $k=\FF_q$ with $q>2$, let $K=k(T)$, and
consider the element
\[
 \alpha=\sum_{j\geq 0}T^{-q^j}\in k((T^{-1})).
\]
Then $\alpha$ is algebraic over $K$, since
$\alpha-\alpha^q=T^{-1}$, and if we let
$r_j=\sum_{i=0}^j T^{-q^i}$, then the rational functions
$r_j$ are much better approximations of $\alpha$ than a naive
translation of Roth's theorem would allow. Indeed,
\[
 H([r_j:1])=q^{q^j},\qquad
 |\alpha-r_j|_\infty=H([r_j:1])^{-q}.
\]
These estimates also show that $\alpha$ is irrational: the order at infinity of the difference of two distinct rational functions is at most the sum of their logarithmic heights.
On the other hand, we have
\[
 r_j=\alpha-\alpha^{q^{j+1}},
\]
and so these approximations, although infinite in number, admit a
particularly simple description in terms of the Frobenius
orbit of $\alpha$.

It is an interesting question, therefore, to find the \emph{right} extension of the Schmidt Subspace Theorem to function fields of positive characteristic.
There is now considerable precedent in Diophantine
geometry for the phenomenon illustrated by the above example; that is,
results in characteristic zero often fail to hold in
positive characteristic due to the existence of the
Frobenius endomorphism. Nevertheless one can sometimes give
positive-characteristic analogues of these results when the action of Frobenius is suitably incorporated
into the description of the set of solutions.

An important example of this phenomenon occurs in the study
of unit equations. In characteristic zero, a consequence of
the subspace theorem (see \cite{ESS}) is that if $\Gamma$ is a finitely
generated subgroup of the multiplicative group of a field,
then the equation
\[
 x_1+\cdots+x_n=1,\qquad x_i\in\Gamma,
\]
has only finitely many solutions for which no nonempty
subsum on the left-hand side vanishes. This is no longer
true in positive characteristic, as can be seen from
the identity
\[
 T^{p^j}+(1-T)^{p^j}=1.
\]
Nevertheless, Derksen and Masser \cite{DerksenMasser}
showed that one can give an effective description of the
solutions to linear equations over finitely generated
multiplicative groups in positive characteristic, in which
Frobenius plays a central role.

A related example occurs in the study of zeros of linear
recurrence sequences. The Skolem--Mahler--Lech theorem
asserts that the set of zeros of a linear recurrence
sequence over a field of characteristic zero is a finite
union of arithmetic progressions along with a finite set.
In positive characteristic, even relatively innocuous
looking linear recurrence sequences, such as the sequence
\[
 (1+T)^n-T^n-1,
\]
can have infinite sets of zeros that contain no infinite
arithmetic progression. Derksen \cite{Derksen} gave a
positive-characteristic analogue of the Skolem--Mahler--Lech
theorem in which sets constructed using powers of $p$ and finite-state automata
appear alongside arithmetic progressions.

Perhaps the most prominent example of this phenomenon, however, is
the Mordell--Lang theorem. In his work on the Mordell--Lang
conjecture for function fields, Hrushovski \cite{Hrushovski}
showed, roughly speaking, that the obstructions to the
characteristic-zero conclusion come from algebraic groups
defined over finite fields. Moosa and Scanlon
\cite{MoosaScanlon} subsequently gave a description of
intersections of subvarieties of semiabelian varieties
defined over finite fields with suitable finitely generated
groups in terms of sums of Frobenius orbits and cosets of
subgroups. Similar considerations arise in the dynamical
Mordell--Lang problem in positive characteristic (see
\cite{CGSZ}).

In light of these results, and particularly in light of the
close relationship between the subspace theorem and results
on unit equations, it is natural to ask whether there is a
positive-characteristic analogue of the subspace theorem
in which one replaces the finite collection of subspaces
that occurs in the classical theorem by families of
subspaces arising from the action of Frobenius. The purpose
of this paper is to give a result of this sort.

To properly state the result, we let $K$ be a finitely generated extension of
$\FF_p$ of positive transcendence degree $d$, and let $k=\FF_q$ denote the elements of $K$ that are algebraic over the prime subfield. 
We fix a normal projective
integral model $X$ of $K$ over $k$ and an ample Cartier
divisor $A$ on $X$. For each prime divisor $v$ of $X$,
we let $\deg_A v$ denote the quantity $A^{d-1}\cdot v$ and take
\[
 |f|_v=q^{-(\deg_A v)v(f)}.
\]
We let $M_K$ denote the resulting set of divisorial
places, with the choice of model and polarization
understood. The product formula now follows by intersecting
a principal divisor with $A^{d-1}$, and so the height
$H$ and inequality \eqref{ineq} still make sense in this
new setting. We note that when $d=1$ we recover the setting of global
function fields, which is of special interest.

We now define the \emph{logarithmic height} of $x$ via the formula $h(x)=\log_q H(x)$ and, given a vector $u$
with entries in $K$ and a power $Q$ of $q$, we write $u^{[Q]}$ for the
vector obtained by raising each of its entries to
the power $Q$. We regard vectors as column vectors throughout.

\begin{thm}\label{main}
Let $S\subseteq M_K$ be finite, let $n\geq 2$, and for each
$v\in S$ let $L_{v,1},\ldots,L_{v,n}$ be linearly independent
linear forms in $n$ variables over $K$. Given $\eps>0$, there
exist a positive integer $m$, a matrix
$M\in\operatorname{Mat}_{n\times m}(K)$, a finite set
$\mathcal U\subseteq K^m$, and positive constants
$\delta,H_0$ with the following property: if
$x\in\PP^{n-1}(K)$ satisfies \eqref{ineq} and $h(x)>H_0$,
then
\begin{equation}\label{matrixcover}
 x^{\mathsf T}M u^{[q^e]}=0
\end{equation}
for some $u\in\mathcal U$, where $e$ is the nonnegative
integer determined by
\begin{equation}\label{scale}
 q^e\leq\delta h(x)<q^{e+1},
\end{equation}
and $M u^{[q^e]}\ne 0$. Moreover, all of the data above
can be computed effectively from a projective presentation
of $X$, the polarization $A$, the given forms, $S$, and
$\eps$ (for rational $\eps>0$).
\end{thm}
We can give a slightly different reformulation which is probably more useful for applications.
\begin{cor}\label{algcor}
In the setting of Theorem~\ref{main}, suppose instead that the forms
at each $v$ have coefficients algebraic over $K$, in a fixed algebraic
closure of the completion $K_v$. Then there is a finite extension
$K'/K$, with full constant field $\FF_{q'}$, and the conclusion of
Theorem~\ref{main} holds with $M$ and $\mathcal U$ defined over $K'$
and with $q$ replaced by $q'$. The height in \eqref{scale} is still
$h(x)=\log_q H(x)$, with a possibly different value of $\delta$.
The resulting hyperplanes over $K'$ intersect $K^n$ in proper linear
subspaces. The data are still effectively computable from algebraic
presentations of the coefficients and the specified places.
\end{cor}
Comparing \eqref{classicalmatrix} and \eqref{matrixcover},
we see that in Theorem \ref{main} we recover essentially the same conclusion
as in the classical subspace theorem, except that we
allow Frobenius to act on the vectors in the finite set
$\mathcal U$ before applying the matrix $M$. It is worth
noting, however, that although the collection of
hyperplanes that arises in this way is in general
infinite, for each sufficiently large $e$ a uniformly bounded
number of hyperplanes suffices to cover all solutions
$x$ for which $q^e\leq\delta h(x)<q^{e+1}$.

We record the following immediate consequence of Theorem~\ref{main}.

\begin{cor}\label{shell}
In the setting of Theorem~\ref{main}, or Corollary~\ref{algcor},
there is an effectively computable positive integer $N$ such
that, for each $B\geq 1$, the points satisfying \eqref{ineq}
with $B\leq h(x)\leq 2B$ lie in a union of at most $N$
proper linear subspaces of $K^n$. For rational $B$ these
subspaces can be computed effectively.
\end{cor}
\begin{proof}
For points of height greater than $H_0$, the integer $e$ in
\eqref{scale} takes at most $1+\lceil\log_q 2\rceil$ values
(and similarly with $q'$ in Corollary~\ref{algcor}).
Each such value of $e$ gives at most $|\mathcal U|$ hyperplanes.
The points of height at most $H_0$ form an effectively
computable finite set by the bounded-height finiteness
property in Section~\ref{jets}, and each lies in a proper
linear subspace.
\end{proof}

Another feature of our result is that it is effective.
We note that an effective version of the classical subspace theorem
has also recently been announced \cite{AlpogeAnn}.\footnote{Who can keep up?}

A nice application is to rational approximation of algebraic elements
in fields of Laurent series. I first heard about this question from Yann Bugeaud.  Given an irrational element
$\alpha\in k((T^{-1}))$, we define its irrationality exponent to be
\begin{equation}\label{mu}
 \mu(\alpha)=\limsup_{\deg B\to\infty}
 \frac{v_\infty(\alpha-A/B)}{\deg B},
\end{equation}
where $A,B\in k[T]$ are relatively prime and $v_\infty$ is the valuation given by order of vanishing at $\infty$ (so $v_{\infty}(T)=-1$). It is
well known that $\mu(\alpha)\geq 2$ and, when $\alpha$ is algebraic over
$k(T)$, the usual Liouville argument gives $\mu(\alpha)<\infty$. Thakur
asked whether the irrationality exponent of every such algebraic
irrational is rational (see \cite{ThakurBook} and Bugeaud
\cite[Problem 1.3]{B}). An important special case, in which $\alpha$
is hyperquadratic, was established by de Mathan \cite{deMathan}.
We show that the answer to Thakur's question is yes in general.

\begin{thm}\label{irrmain}
Let $k$ be a finite field and let $\alpha\in k((T^{-1}))\setminus k(T)$
be algebraic over $k(T)$. Then $\mu(\alpha)$ is rational. Moreover, for
each rational $\eps>0$, there are only finitely many accumulation values
of the ratios in \eqref{mu} that are greater than $2+\eps$, and these
values are rational and can be computed effectively from the minimal
polynomial of $\alpha$ together with the specification of its Laurent
series branch.
\end{thm}

Thakur \cite{Thakur} and Schmidt \cite{Schmidt} showed that every
rational number greater than or equal to $2$ occurs as the irrationality
exponent of an algebraic irrational Laurent series over any given
finite field. We thus obtain the following description of the set of
possible irrationality exponents.

\begin{cor}\label{spectrum}
Let $k$ be a finite field. Then
\[
 \{\mu(\alpha):\alpha\in k((T^{-1}))\setminus k(T),\
             \ \alpha\text{ algebraic over }k(T)\}
 =\Qrat\cap[2,\infty).
\]
\end{cor}

We note that the effectivity in Theorem~\ref{irrmain} gives a procedure
for computing $\mu(\alpha)$ to arbitrary prescribed precision. It also
allows one to determine its exact value when $\mu(\alpha)>2$. The
argument does not, however, give a procedure that necessarily terminates
when $\mu(\alpha)=2$ and one requires its exact value.
\section{Outline of the proofs}

The machine's proof differs considerably from the classical proof
of the subspace theorem over number fields, and is closer
in spirit to the Wronskian arguments used in characteristic-zero
function fields. The key difference here is that, whereas
in characteristic zero Wronskians detect linear dependence
over the constant field, we must use Hasse derivatives to detect
linear dependence over the subfields $K^Q$, where $Q$ is
a power of $q$. The main idea is to allow $Q$ to vary with
the height of the point under consideration. This enables
us both to force a linear dependence over $K^Q$ and to
control the heights of the $Q$-th roots of the coefficients
of the resulting relation.

We give a brief overview of the proof of Theorem~\ref{main}. The proof can be broken
up into several key steps, which we describe below.

\medskip
\noindent
{\it Step 1: Enlarging the tuple.}
One of the difficulties in proving the subspace theorem
is that we are given different systems of linear forms at
different places. We first enlarge the tuple
$x=(x_1,\ldots,x_n)$ by replacing it with a tuple $y$
consisting of the elements $b_jx_i$, where the $b_j$ form
a basis for a suitably chosen finite-dimensional
$k$-subspace of $K$. The point of doing this is that,
at each place in $S$, we can now incorporate many copies
of each of the given linear forms into a change of basis
over the constant field. The cost of enlarging the tuple
in this way is non-trivial, but as it turns out it is offset by
the gains we obtain from incorporating these new forms.

\medskip
\noindent
{\it Step 2: Detecting linear dependence.} 
Let $Q=q^e$ and let $y$ be the tuple produced in Step 1. We construct a matrix $J_Q(y)$ whose entries
are Hasse derivatives of the entries of $y$. The important
property of this matrix is that its rank over $K$ is
precisely the dimension of the span of the entries of
$y$ over $K^Q$. For function fields of higher
transcendence degree we need to use multivariate Hasse derivatives
and must first establish bounds on the poles that these operators introduce.

\medskip
\noindent
{\it Step 3: Ruling out full rank for sufficiently good approximations.}
If the matrix has full column rank, we can use a nonzero
Wronskian determinant to bound the quality of the
approximation. More precisely, if $\Lambda_S(x)$ denotes
the negative logarithm to the base $q$ of the left-hand
side of \eqref{ineq}, we obtain an inequality of the form
\[
 \Lambda_S(x)\leq (n+\eps/2)h(x)+C_1Q+C_2,
\]
where $C_1$ and $C_2$ are independent of $x$ and $Q$.
Taking $Q$ to be the largest power of $q$ not exceeding
$\delta h(x)$, for a suitably small positive constant
$\delta$, we see that this inequality is incompatible
with \eqref{ineq} when $h(x)$ is sufficiently large.

\medskip
\noindent
{\it Step 4: Obtaining a relation of the desired form.}
We thus have a linear dependence among the entries of
$y$ over $K^Q$. Using the minors of $J_Q(y)$, we can
obtain such a relation
\[
 \sum_{i,j} u_{ij}^Q b_jx_i=0
\]
in which the heights of the elements $u_{ij}$ are bounded
by a constant multiple of $h(x)/Q+1$. It is at this point
that the choice of $Q$ made in the preceding step comes into play as it not only ensures the
existence of a relation, but it also ensures that the
heights of the $u_{ij}$ are bounded independently of $x$.
Since the constant field is finite, there are only
finitely many possible tuples $(u_{ij})$. Finally, we
use the fact that the $b_j$ are linearly independent
over $K^Q$ for all sufficiently large powers $Q$ of $q$
to ensure that the relation obtained in this way gives
a nonzero linear form in the original variables.

I must admit that I have not made enough effort to clean up what appears below, but I intend to return to this when I post a version on arXiv.
\section{Heights and Hasse Wronskians}\label{jets}
We use the model $X$ and polarization $A$ fixed in the introduction.
For brevity put $d_v=\deg_A v$. For a nonzero tuple $x$ put
\[
 m_v(x)=\min_i v(x_i),\qquad h(x)=-\sum_v d_v m_v(x),
 \qquad h(f)=h(1,f).
\]
As usual $v(0)=+\infty$. For a nonzero linear form $L$, let $m_v(L)$
be the minimum of the orders of its coefficients. Taking logarithms in
\eqref{ineq} gives
\begin{equation}\label{logineq}
 \Lambda_S(x)>(n+\eps)h(x),
\end{equation}
where
\[
 \Lambda_S(x)=\sum_{v\in S}d_v\sum_{i=1}^n
 \bigl(v(L_{v,i}(x))-m_v(x)-m_v(L_{v,i})\bigr).
\]
We allow $\Lambda_S(x)=+\infty$ when one of the forms vanishes at $x$.

We first recall a finiteness property of this height. For an integral
Weil divisor $D$ on $X$ write
\[
 \LL(D)=\{f\in K^\times:\operatorname{div}(f)+D\geq0\}\cup\{0\}.
\]
For each $B$ there are only finitely many effective divisors $D$ with
$(A^{d-1}\cdot D)\leq B$. Indeed, after replacing $A$ by a very ample
multiple we can use the projective embedding and the finiteness of the
set of effective cycles of bounded degree defined over a finite field
(equivalently, the finiteness of the rational points of the corresponding
Chow varieties). The spaces $\LL(D)$ are finite-dimensional over $k$,
being the spaces of global sections of the corresponding reflexive
sheaves. Thus the set of $f\in K$ with $h(f)\leq B$ is finite, and so
is the set of projective points of bounded height. These sets can be
computed: enumerate cycles of the indicated degrees via their Chow
forms, retain the effective divisors on $X$, and compute their spaces
of sections. Alternatively one can bound equations of subvarieties
of the given degree in the fixed projective embedding. For projective
points use affine charts and the inequality $h(x_i/x_j)\leq h(x)$
whenever $x_j\ne0$.

Choose a separating transcendence basis $t=(t_1,\ldots,t_d)$ for $K/k$.
For a multi-index $\alpha\in\mathbb N^d$ let $D^\alpha$ denote the
Hasse derivative determined by the Taylor homomorphism
\[
 \theta_t:K\longrightarrow K[[U_1,\ldots,U_d]],\qquad
 \theta_t(f)=\sum_\alpha D^\alpha(f)U^\alpha,
\]
which sends $t_i$ to $t_i+U_i$ and is the identity modulo $(U)$.
The homomorphism exists and is unique by separability. We will need
some control on the poles introduced by these operators.

\begin{lem}\label{localder}
There is a finite set $T$ of prime divisors, containing $S$, and there
are nonnegative integers $c_v$ for $v\in T$ such that
\begin{align}
 v(D^\alpha f)&\geq 0 &&(v\notin T,\ f\in\cO_v),\label{goodder}\\
 v(D^\alpha f)&\geq v(f)-c_v|\alpha| &&(v\in T,\ f\in K^\times).\label{badder}
\end{align}
Here $|\alpha|=\alpha_1+\cdots+\alpha_d$. The set $T$ and the constants
$c_v$ can be computed effectively.
\end{lem}
\begin{proof}
On a nonempty open subset of $X$ the $t_i$ define an \'etale morphism
to affine $d$-space. On this open subset the Taylor homomorphism
preserves the local rings: this follows by the infinitesimal lifting
property of an \'etale morphism, applied at each finite truncation of the
power series ring. Take $T$ to contain the codimension-one components
of the complement of this open set and the places in $S$. This proves
\eqref{goodder}.

Fix $v\in T$ and a uniformizer $\pi\in\cO_v$. Since $X$ is normal and
$k$ is perfect, $X$ is smooth at the generic point of $v$. Choose
functions $z_1,\ldots,z_d$ giving \'etale coordinates on an open
neighborhood of this point. Thus the Taylor homomorphism $\theta_z$
sends $\cO_v$ into $\cO_v[[Z_1,\ldots,Z_d]]$. Write
\[
 \theta_z(t_i)-t_i=\sum_{|\beta|\geq1}a_{i\beta}Z^\beta.
\]
Choose an integer $m\geq0$ such that $\pi^m t_i\in\cO_v$ for every $i$.
The series $\theta_z(\pi)(\pi Z)/\pi$ has integral coefficients and
constant term $1$. Applying the Taylor homomorphism to $\pi^m t_i$
and substituting $\pi Z$ therefore shows that
\[
 v(a_{i\beta})\geq -m-|\beta|.
\]
The matrix $J=(a_{i,e_j})_{i,j}$ of linear coefficients is invertible
because both $t$ and $z$ are separating transcendence bases. Choose
$b\geq0$ with the entries of $J^{-1}$ of order at least $-b$. For
$a\geq m+b+2$, the vector of power series
\[
 \Phi(V)=(\pi^a J)^{-1}\bigl(\theta_z(t)(\pi^a V)-t\bigr)
\]
has coefficients in $\cO_v$, no constant term, and linear part $V$.
Indeed the coefficients of degree $r\geq2$ have order at least
$a(r-1)-b-m-r\geq0$. It follows by recursive inversion of formal
power series that $\Phi$ has a compositional inverse $\Psi$ over
$\cO_v$. Set $c_v=a+b$ and substitute
\[
 Z=\pi^a\Psi((\pi^a J)^{-1}\pi^{c_v}U)
\]
in the homomorphism $\theta_z$. This sends $t_i$ to $t_i+\pi^{c_v}U_i$
and reduces to the identity modulo $(U)$, and hence is precisely
$\theta_t$ followed by the substitution $U\mapsto\pi^{c_v}U$.
Moreover the substituted $Z$ has coefficients in $\pi\cO_v$ and zero
constant term. The resulting homomorphism sends $\cO_v$ into
$\cO_v[[U]]$ and $\pi$ to $\pi$ times a unit in that ring. Writing
$f=\pi^{v(f)}f_0$ with $f_0\in\cO_v^\times$ proves \eqref{badder}.

All the choices here can be found by computing the \'etale loci of
rational coordinate maps and the relevant orders of vanishing. In
particular one can search through tuples of functions regular at $v$
until an \'etale coordinate system is obtained. This proves effectivity.
\end{proof}

Fix $Q=q^e$. As in the usual Hasse Wronskian construction (see
\cite{GV,W} for the case of curves), given $y=(y_1,\ldots,y_N)\ne0$
consider the matrix
\[
 J_Q(y)=\bigl(D^\alpha y_j\bigr)_{0\leq\alpha_i<Q,\ 1\leq j\leq N}.
\]
Its rank $r$ over $K$ is the dimension of the span of the entries of
$y$ over $K^Q$. Indeed, $[K:K^Q]=Q^d$ and the monomials $t^\beta$
with $0\leq\beta_i<Q$ form a basis of $K$ over $K^Q$, since a
separating transcendence basis over a perfect field is a $p$-basis.
The indicated Hasse derivatives are $K^Q$-linear: the Taylor series
of a $Q$-th power is constant modulo $(U_1^Q,\ldots,U_d^Q)$.
Ordering the monomials and derivative indices first by total degree
and then lexicographically, the matrix of their derivatives is upper
triangular with diagonal entries $1$. The assertion about rank follows.

With this ordering of the rows, take the first $r$ rank-increasing
rows, with indices $\alpha_1,\ldots,\alpha_r$, and put
\[
 s=\sum_{i=1}^r|\alpha_i|\leq rd(Q-1).
\]
For each set $I$ of $r$ columns let $W_I$ be the corresponding minor
using these rows. For $a\in K^\times$ the product rule shows that
multiplying all the entries of $y$ by $a$ gives a lower triangular
row operation with diagonal entries $a$. All other derivatives in a
row have smaller total degree and still have indices in the box
$0\leq\alpha_i<Q$. Each skipped row is in the span of the earlier
selected rows. Thus the selected indices are unchanged and
$W_I(ay)=a^rW_I(y)$.

Put $c_v=0$ for $v\notin T$ and $C_X=\sum_v d_v c_v$.
Scaling $y$ locally by $\pi^{-m_v(y)}$, applying Lemma~\ref{localder}
to the resulting integral entries and then using the scaling identity
for the minors, we obtain
\begin{equation}\label{basic}
 v(W_I)\geq r m_v(y)-c_v s
\end{equation}
for every $I$ and every $v$.

\begin{lem}\label{roots}
If $r<N$, there is a relation $\sum_j u_j^Q y_j=0$ with one $u_j=1$ and
\[
 Qh(u_j)\leq r h(y)+C_Xs
 \qquad\text{for every }j.
\]
\end{lem}
\begin{proof}
Take a basis of columns $I$ and express another column in it. The
coefficients belong to $K^Q$ by the rank computation and are given
by signed ratios $W_J/W_I$ by Cramer's rule on the selected rows.
By \eqref{basic} their polar divisors are bounded by the effective
Weil divisor
\[
 \operatorname{div}(W_I)-r\sum_v m_v(y)[v]+s\sum_v c_v[v],
\]
whose degree with respect to $A$ is $rh(y)+C_Xs$ by the product formula.
Take $Q$-th roots and use $h(u^Q)=Qh(u)$.
\end{proof}

Thus when $Q$ is comparable to $h(y)$, the $Q$-th roots of the
coefficients of a relation have bounded height. Note that although the
jet matrix has $Q^d$ rows, the sum of the orders of the selected
derivatives is only $O(Q)$.

\section{Proof of Theorem~\ref{main}}
Write $H_x=h(x)$. We first enlarge the tuple so that each of the
given forms can be used many times in one determinant.
Choose an effective Cartier divisor $D$ bounding the poles of every
coefficient of every $L_{v,i}$ (one can take a sum of sufficiently
large hypersurface sections). Take $E$ to be a sufficiently large
multiple of an effective very ample divisor and write
\[
 U=\LL(E),\quad V=\LL(E+D),\quad a=\dim_k U,\quad b=\dim_k V.
\]
By the Hilbert polynomial, $\dim_k\LL(E+D)/\dim_k\LL(E)\to1$
as the multiple tends to infinity, so we can and do arrange
$nb/a<n+\eps/2$.
Fix bases $(a_j)$ of $U$ and $(b_j)$ of $V$. The tuple
\[
 y=(b_j x_i)_{i,j},\qquad N=nb,\qquad h(y)=h(x)+h(b_1,\ldots,b_b)
\]
allows us to use constant changes of columns at every place.

Suppose first that $J_Q(y)$ has rank $N$. Use the single nonzero
determinant $W$ of Section~\ref{jets}. At each $v\in S$
the $na$ expressions
\[
 a_j L_{v,i}(x),\qquad 1\le j\le a,\quad 1\le i\le n,
\]
are independent as \emph{formal} $k$-linear forms in the $N$ entries of
$y$. Indeed, each coefficient of $a_j L_{v,i}$ belongs to $V$, and a
relation would give a $K$-linear relation among the $L_{v,i}$ with
coefficients in the span of the $a_j$. Independence first over $K$ and
then over $k$ forces all coefficients to vanish. Extend these forms
to a basis. This column operation changes the determinant by a nonzero constant.

The other $N-na$ entries in the new basis have order at least $m_v(y)$.
At $v\in S$ a derivative of order $|\alpha|$ loses at most
$c_v|\alpha|$ by \eqref{badder}.
Consequently, writing $\lambda_{v,i}(x)$ for the summand in parentheses
in the definition of $\Lambda_S$, we have
\[
 \ord_v(W)\ \ge\
 N m_v(y)+a\sum_i\lambda_{v,i}(x)-c_v s-O_v(1).
\]
Indeed $v(a_j L_{v,i}(x))-m_v(y)$ equals $\lambda_{v,i}(x)$ plus
$v(a_j)+m_v(L_{v,i})-m_v((b_j)_j)$. Exact vanishing would already
contradict full rank. Outside $S$ use \eqref{basic}. Summing and
using the product formula for $W$ gives
\begin{align*}
 a\Lambda_S(x)&\le N h(y)+C_Xs+O(1),\\
 \Lambda_S(x)&\le (n+\eps/2)H_x+C_1 Q+C_2
\end{align*}
with effectively computable positive constants. For clarity, put
\[
 B_0=h(b_1,\ldots,b_b),\qquad
 E_v=\sum_{i=1}^n\sum_{j=1}^a
 |v(a_j)+m_v(L_{v,i})-m_v((b_j)_j)|.
\]
Then one may take
\begin{align*}
 C_1&=1+\frac{NdC_X}{a},\\
 C_2&=1+\frac{NB_0+\sum_{v\in S}d_v E_v}{a}.
\end{align*}

Take $\delta=\eps/(8C_1)$ and, for $H_x\geq 1/\delta$, let $Q=q^e$
be the largest power of $q$ not exceeding $\delta H_x$. If
$H_x>4C_2/\eps$, the full-rank bound contradicts \eqref{logineq}.
Consequently Lemma~\ref{roots} gives a nonzero relation
\begin{equation}\label{cover}
 \sum_{i=1}^n\left(\sum_{j=1}^b b_j u_{ij}^Q\right)x_i=0,
\end{equation}
with $u_{ij}\in K$. Since $Q>\delta H_x/q$, the estimate in that lemma
implies, for every $i,j$,
\[
 h(u_{ij})\leq Nq/\delta+NB_0+NdC_X.
\]
There are only finitely many functions with this property: one enumerates
the effective divisors of degree at most the integer part of the bound
and takes the union of their spaces of sections, as explained in
Section~\ref{jets}. This also gives an
algorithm for constructing a finite list of all the possible nonzero
vectors $u=(u_{ij})_{i,j}$.

It remains to show that \eqref{cover} is nontrivial as a linear form
in the $x_i$. To see this, observe that the $b_j$ are linearly
independent over $K^{q^e}$ for all sufficiently large $e$. Indeed,
the dimensions of their spans over the decreasing fields $K^{q^e}$
are nondecreasing and eventually stabilize. A subset that is a basis
at stabilization remains a basis for all subsequent $e$. By uniqueness
of the coefficients, the expansion of each $b_j$ in this basis has
coefficients in $\bigcap_{e\geq 0}K^{q^e}=k$, where the equality follows
by considering orders of vanishing. Thus the stabilized rank is $b$,
since the $b_j$ are linearly independent over $k$.

The first $e_0$ for which the rank is $b$ can be computed by applying
the jet rank test to $(b_1,\ldots,b_b)$ for successive powers of $q$.
Taking $H_0=\max\{1/\delta,4C_2/\eps,q^{e_0}/\delta\}$ ensures $e\geq e_0$ and the preceding height requirements.
As $u$ is nonzero, at least one of the coefficients in \eqref{cover}
is nonzero. We now take $m=nb$ and let $M$ be the $n\times nb$ block
diagonal matrix whose $n$ diagonal blocks are the row vector
$(b_1,\ldots,b_b)$. Then \eqref{cover} is precisely \eqref{matrixcover}.
This proves Theorem~\ref{main}, including its effectivity. \hfill$\square$

\section{Algebraic coefficients and the shape of the cover}\label{alg}
Suppose now that $K_0$ is a finitely generated field of positive
transcendence degree over $\FF_p$, with full constant field $k_0$, and that the forms at $v$ have coefficients algebraic over
$K_0$ with a specified extension of $v$ normalized to agree with $v$
on $K_0$. Take a finite normal extension $K/K_0$ containing the
coefficients, with full constant field $k=\FF_q$. Let $X$ be the
normalization of the original model $X_0$ in $K$, with the ample
Cartier divisor given by pullback of the original polarization.
For each $v$ choose
the specified place $w_v$ above it. At each $w\mid v$ use the forms
obtained by transporting those at $w_v$ by an automorphism taking
$w_v$ to $w$. Such automorphisms exist by normality, also in the
presence of a purely inseparable part, where places extend uniquely.

Write $S'$ for the places over $S$. For $x$ over $K_0$, each local
summand at $w$ is the original summand multiplied by the ramification
index $e(w/v)$ when using integral orders upstairs. Hence
\begin{equation}\label{lift}
 h_K(x)=\rho h_{K_0}(x),\qquad
 \Lambda_{S'}(x)=\rho\Lambda_S(x),\qquad
 \rho=\frac{[K:K_0]}{[k:k_0]} .
\end{equation}
Indeed the projection formula, with the change of constant fields,
gives $d_w=f(w/v)d_v/[k:k_0]$, and
$\sum_{w\mid v}e(w/v)f(w/v)=[K:K_0]$ by finiteness of the
normalization over the discrete valuation ring at $v$. In particular the coefficient
$n+\eps$ is preserved. Applying Theorem~\ref{main} upstairs and
intersecting each kernel with $K_0^n$ gives a proper $K_0$-linear
subspace (possibly zero). The normal vectors in \eqref{cover} are
allowed to be over $K$. In the notation of Theorem~\ref{main}, the
relevant scale is now $q^e\leq\delta\rho h_{K_0}(x)<q^{e+1}$.
All these operations are effective for finite extensions given by
algebraic data and specified places: one computes a normal extension,
its full constant field, the normalization of the model, the places
above $S$, and the ramification indices. A basis for $K$ over $K_0$ also lets one compute each
intersection with $K_0^n$ by ordinary linear algebra. This proves Corollary~\ref{algcor}.

\subsection*{Why moving subspaces occur}
Let $K_0=\FF_q(t)$ with $q>3$, and work at $t=0$. Put
\[
 \alpha=\sum_{j\ge0}t^{q^j},\qquad
 r_m=\sum_{j=0}^{m}t^{q^j},\qquad H=q^m.
\]
We have $\alpha-\alpha^q=t$ and $r_m=\alpha-\alpha^{q^{m+1}}$.
For the three independent forms $X_1-\alpha X_2,X_2,X_3$ the points
\[
 [r_m:1:z],\qquad 0\ne z\in\FF_q[t],\quad\deg z\le H,
\]
have height $H$ and $\Lambda_{\{0\}}\ge qH$. They are exceptional
for every $0<\eps<q-3$. At each $m$ they lie on a line
$X_1-r_m X_2=0$ of the form \eqref{cover} over a fixed finite extension.

These lines are distinct. Each member of a finite collection of fixed proper projective linear
subspaces of $\PP^2$ meets each sufficiently late line in at most one point.
Nor can finitely many point orbits of maps $x\mapsto M x^{p^a}$ with
$a>0$ and $M$ invertible make up the difference. Over a fixed global
function field their heights satisfy
$h_{j+1}=p^a h_j+O(1)$, by applying $M$ and $M^{-1}$. An orbit
of bounded height is finite as a set, and an unbounded orbit eventually
grows geometrically in height. This gives only $O(\log(2+H))$ distinct
points up to height $H$, compared with $q^{H+1}-1$ on the displayed line.

\subsection*{Why a linear image can be necessary}
Even in two variables, consider $\beta=\sum_{j\ge0}t^{p^j}$ over
$\FF_p(t)$ for $p\ge5$. The squares of its truncations approximate
$\beta^2$ with limiting ratio $p/2>2$. Indeed the height is $2p^m$
and the error has order $p^{m+1}+1$. Yet $\beta^2$ cannot be an
accumulation point of an orbit of $g(x)=M(x^{p^a})$ for
$M\in\operatorname{PGL}_2(\FF_p(t))$ and $a>0$.

To see this, chordal distance satisfies
$\Delta(gx,gy)\le C\Delta(x,y)^{p^a}$, since $M$ is Lipschitz.
Two sufficiently close iterates, $d$ steps apart, stay close with
distance tending to zero. In fact, given such a pair of iterates $x_j,x_{j+d}$, the inequality
implies $\Delta(x_{j+r},x_{j+d+r})\to 0$ as $r\to\infty$. By
continuity, every subsequential limit of the orbit is fixed by $g^d$. This would give a linear dependence of
$1,\beta^2,(\beta-c)^2,\beta^2(\beta-c)^2$ over $\FF_p(t)$,
where $c=\sum_{j=0}^{ad-1}t^{p^j}$. These four polynomials in $\beta$
are independent since $2c\ne0$ and $\beta$ has degree $p$ (the map
$t=\beta-\beta^p$ has degree $p$).

\section{Specialization on a Frobenius graph}\label{graph}
For the next applications we return to global function fields.
In particular $X$ is now a smooth projective geometrically integral
curve over $k=\FF_q$. We consider the families furnished by
Theorem~\ref{main} in the case $n=2$. Each coordinate of a normal vector is of the form
$\sum_j b_j u_j^{q^e}$. Such an expression can be viewed as the
restriction of the rational function $\sum_j b_j(P)u_j(R)$ on
$X\times_k X$ to the graph of the $e$-th power of Frobenius. We will
use this interpretation to study the heights of ratios of two such
coordinates, and the orders to which they approximate a fixed function.

Let $F$ be the $q$-power Frobenius of $X$ over $k=\FF_q$.
For $G\in k(X\times X)^\times$ write
$G_e(P)=G(P,F^e P)$, and put $Q=q^e$. This is a well-defined nonzero
rational function for all sufficiently large $e$, since the distinct
graphs $\Gamma_e$ can occur only finitely often as components of the
divisor of $G$. Let $d$ be the degree of the polar divisor of $G$ on
the generic fibre of the \emph{first} projection, so $d$ measures
degree in the second variable.

\begin{lem}\label{spec}
We have
\[
 h_K(G_e)=dQ+O_G(\sqrt Q).
\]
At any fixed closed point $w$ of $X$, on each residue class of $e$
modulo $\deg_k w$ there is an integer $\ell$ such that
\[
 w(G_e)=\ell Q+O_{G,w}(1).
\]
If $d=0$ then $G$ comes from the first factor and $G_e$ is fixed.
\end{lem}
\begin{proof}
Work over $\bar k$ for the intersection calculation. Let $D$ and $Z$
be the pole and zero divisors of $G$ with no common component.
On restriction to $\Gamma_e$ any cancellation is confined to the
finite set $D\cap Z$. At each such point the ideal of the two local
equations contains some fixed power $\mathfrak m^b$ of the maximal
ideal. Since the graph projects isomorphically onto the first factor,
the image of $\mathfrak m$ generates the maximal ideal on the graph.
Thus the minimum of the two intersection orders is at most $b$,
independently of $e$. It follows that
$h_K(G_e)=D\cdot\Gamma_e+O(1)$.

For $A=X\times\{P_0\}$ and $B=\{P_0\}\times X$, set
\[
 E=D-dA-(D\cdot A)B,\qquad U_e=\Gamma_e-A-QB .
\]
Both are orthogonal to $A$ and $B$, since $D\cdot B=d$ and the
graph meets $A,B$ in degrees $Q,1$. Its normal bundle is
$(F^e)^*T_X$, so $\Gamma_e^2=(2-2g)Q$ and $U_e^2=-2gQ$.
The Hodge index theorem applied to the ample class $A+B$ gives
$|E\cdot U_e|^2\le(-E^2)(2gQ)$. This proves the height estimate
because $D\cdot\Gamma_e=dQ+D\cdot A+E\cdot U_e$.

For the local assertion take a geometric point $P$ over $w$.
On the chosen progression $R=F^eP$ is fixed. In completed local
coordinates $x,z$ at $(P,R)$ from the two factors, write
$G=z^\ell U(x,z)/V(x,z)$, where neither power series is divisible
by $z$. Along $\Gamma_e$ the order of $z$ in $x$ is $Q$.
For large $Q$ the orders of $U,V$ are therefore those of
$U(x,0),V(x,0)$, respectively. This proves the assertion, since
extension of the finite constants is unramified. Finally degree zero
means that $G$ is constant on the projective geometrically integral
generic fibre, hence belongs to the first copy of $K$.
\end{proof}

\begin{rem}\label{effectivegraph}
The integer $d$ and the local slopes $\ell$ in Lemma~\ref{spec} are
computable. The former is the degree of the polar divisor of $G$ on
the generic fibre, and the latter is the order of $G$ along
$X_{\bar k}\times\{F^aP\}$ for the residue class $a$ of $e$ under
consideration. These are divisor computations over finitely presented
function fields (for the latter one needs only a finite extension of
the constants over which $P$ is rational).
\end{rem}

\subsection*{Descent of a family of points}
If $K/K_0$ is Galois and $G_e\in K_0$ for infinitely many $e$, then
$G_e\in K_0$ for all sufficiently large $e$. Indeed each
$\sigma\in\operatorname{Gal}(K/K_0)$ acts diagonally on
$K\otimes_k K$ and its fraction field, even if it acts nontrivially
on $k$. This action commutes with restriction wherever defined,
since $\sigma(bu^Q)=\sigma(b)\sigma(u)^Q$. Thus $\sigma(G)-G$ vanishes
on infinitely many distinct graphs, forcing $\sigma(G)=G$.
This observation will allow us to keep entire tails of orbits
in the final application.

\section{Irrationality exponents}\label{irr}
We prove Theorem~\ref{irrmain}. Put $K_0=\FF_{q_0}(T)$ and let
$v=v_\infty$ be normalized by $v(T)=-1$. We assume throughout that
$\alpha\in\FF_{q_0}((T^{-1}))$ is algebraic and irrational over $K_0$.
We will use a finite Galois extension $K/K_0$ containing $\alpha$.
Such an extension exists: the monic minimal polynomial of $\alpha$
is separable. Indeed, if it were inseparable, differentiating the
relation it gives for $\alpha$ with respect to $T$ in the Laurent series
field would show that the coefficientwise derivative of this polynomial
vanishes at $\alpha$. By monicity and minimality this derivative is zero.
All the coefficients would then be $p$-th powers in $K_0$ and the
polynomial itself would be a $p$-th power, a contradiction.

Let $k=\FF_q$ be the full constant field of $K$, choose a place $w$
of $K$ above the place of $K_0(\alpha)$ prescribed by the Laurent
series embedding, and put $e_w=e(w/v)$ and
$\rho=[K:K_0]/[k:\FF_{q_0}]$, as in Section~\ref{alg}. For any reduced
fraction $r=A/B$ tending to $\alpha$ we have
\[
 h_{K_0}(r)=\max\{\deg A,\deg B\}=\deg B+O_\alpha(1).
\]
For the forms $X_1-\alpha X_2,X_2$ at $v$ and $x=[r:1]$, the local
quantity is $\Lambda_{\{v\}}(x)=v(r-\alpha)+O_\alpha(1)$.
Consequently, given a rational $\eps>0$, all sufficiently large reduced
denominators with approximation ratio greater than $2+\eps$ are
covered by Theorem~\ref{main} applied upstairs with $\eps/2$.

In particular, each such fraction is of the form
\begin{equation}\label{family}
 r=G_e,\qquad G(P,R)=-\frac{A_2(P,R)}{A_1(P,R)},\qquad
 A_i(P,R)=\sum_j b_j(P)u_{ij}(R),
\end{equation}
where $G$ belongs to a fixed effectively computable finite collection
of rational functions on $X\times_k X$ and $G_e(P)=G(P,F^eP)$.
Here we omit tuples with $A_1=0$, since a nonzero specialized normal
for a point $[r:1]$ cannot have first coordinate zero. We also omit
$G=0$, which yields a fixed fraction only.

Suppose now that we have a sequence of such fractions with denominator
degrees tending to infinity. We may pass to a subsequence for which
$G$ is fixed and $e$ lies in a fixed residue class modulo $\deg_k w$.
We have $e\to\infty$ by \eqref{scale} and \eqref{lift}. Furthermore,
$G$ is not constant on the generic fibre of the first projection,
so its degree $d$ in the second variable is positive. In particular
$G-\alpha(P)\ne0$. Lemma~\ref{spec} applied to $G$ and to
$G-\alpha(P)$ gives, with $Q=q^e$,
\begin{align*}
 \deg B&=\frac{dQ+O(\sqrt Q)}{\rho}+O(1),\\
 v(r-\alpha)&=\frac{\ell Q+O(1)}{e_w}.
\end{align*}
Thus on this subsequence the approximation ratios converge to
\begin{equation}\label{limit}
 \frac{\rho\ell}{e_w d}.
\end{equation}
There are only finitely many possibilities, and each is rational. This
also excludes an infinite limsup.

For completeness, the inequality $\mu(\alpha)\geq 2$ follows by the
usual linear algebra argument. Given $N\geq1$, we can choose a nonzero
polynomial $B$ of degree at most $N$ such that the coefficients of
$T^{-1},\ldots,T^{-N}$ in $B\alpha$ vanish. Taking $A$ to be the polynomial
part of $B\alpha$ gives $v(\alpha-A/B)\geq N+1+\deg B$. Upon reducing
the fraction the degree of the denominator does not increase, and the
reduced denominators are unbounded, since these fractions converge to
the irrational element $\alpha$. This proves the desired inequality.
If $\mu(\alpha)>2$, choosing $0<\eps<\mu(\alpha)-2$ now shows that
$\mu(\alpha)$ is one of the numbers in \eqref{limit}.

We next establish the assertion concerning effectivity, for which it
is important to distinguish the candidate values in \eqref{limit}
from those that actually occur. From the finite list \eqref{family},
retain only the functions $G$ of positive degree in the second variable
that satisfy $\sigma(G)=G$ for every $\sigma\in\operatorname{Gal}(K/K_0)$,
where the action is the diagonal action described in Section~\ref{graph}.
The descent observation in that section shows that any family containing
infinitely many $K_0$-rational fractions is retained, and conversely all
sufficiently large terms of a retained family belong to $K_0$. For each
retained function and each residue class of $e$ modulo $\deg_k w$, compute
the integer $d$ for $G$ and the slope $\ell$ for $G-\alpha(P)$ as in
Remark~\ref{effectivegraph}. Retain the number in \eqref{limit} if it
is greater than $2+\eps$.

Every number retained in this last step is an actual accumulation value:
indeed $d>0$, $\ell>0$ and hence the fractions in that progression tend
to $\alpha$, have unbounded denominator degrees, and have approximation
ratios tending to \eqref{limit}. Conversely, the preceding argument
shows that every accumulation value greater than $2+\eps$ occurs in
this list. All the tests are effective. This completes the proof of
Theorem~\ref{irrmain}. \hfill$\square$

\begin{proof}[Proof of Corollary~\ref{spectrum}]
One inclusion follows from Theorem~\ref{irrmain} and the inequality
$\mu(\alpha)\geq 2$. The other follows from Thakur \cite{Thakur}
and Schmidt \cite{Schmidt}.
\end{proof}

\subsection*{Effectively approximating the irrationality exponent}
Given a rational $\eta>0$, compute the list of accumulation values
above $2+\eta$. If the list is nonempty, its largest member is
$\mu(\alpha)$. If the list is empty, then $2\leq\mu(\alpha)\leq 2+\eta$.
In particular we can approximate $\mu(\alpha)$ with arbitrarily small
certified error. Taking $\eta=2^{-j}$ for successive positive integers
$j$ gives a procedure that determines the exact rational value whenever
$\mu(\alpha)>2$. As noted in the introduction, it is not clear from
this argument how to make the procedure terminate with the exact value
when $\mu(\alpha)=2$.

\subsection*{An exact description away from limiting values}
In fact we obtain somewhat more information about the good rational
approximations themselves. Let $\tau>2$ be outside the set of accumulation
values of the ratios (for example, $\tau$ may be irrational). Up to
finitely many exceptions, the reduced fractions with approximation
ratio greater than $\tau$ form a finite union of sets
\[
 \{G(P,F^{a+jm}P): j\geq j_0\},\qquad m=\deg_k w.
\]
To see this, apply the preceding argument with a rational $\eps$ in
$(0,\tau-2)$. Keep only families and residue classes for which infinitely
many terms have ratio greater than $\tau$ and belong to $K_0$. By descent
all sufficiently large terms of each retained family belong to $K_0$.
The approximation ratios along the progression converge to the same
limit as on the selected subsequence, which must exceed $\tau$ by our
assumption on $\tau$. Thus every sufficiently late term is a solution,
and the covering shows that only finitely many solutions are missed.
At a limiting threshold the covering still holds, but the asymptotic
estimates alone do not decide the strict inequality.

\section{Approximation at several places}\label{multiplace}
The proof of Theorem~\ref{irrmain} applies more generally to the
problem of approximating a prescribed element at each of finitely many
places of a global function field. Let $K_0$ be such a field with full
constant field $k_0$, let $S$ be a finite nonempty set of places, and for
each $v\in S$ fix an element $\alpha_v\in (K_0)_v$ algebraic over $K_0$.
For $r\in K_0$ with $r\ne\alpha_v$ for all $v\in S$ put
\[
 a_v(r)=(\deg_{k_0}v)\bigl(v(r-\alpha_v)-\min\{0,v(r)\}
                          -\min\{0,v(\alpha_v)\}\bigr).
\]
Thus $a_v$ is the logarithmic proximity to $[\alpha_v:1]$ at $v$,
with the degree of the place included in the normalization. We take
$\min\{0,v(0)\}=0$.

\begin{thm}\label{multi}
For every rational $\eps>0$ the set of accumulation vectors of
\[
 \left(\frac{a_v(r)}{h_{K_0}(r)}\right)_{v\in S},
 \qquad h_{K_0}(r)\to\infty,
\]
whose coordinates sum to more than $2+\eps$ is a finite set of rational
vectors. This set can be computed effectively from the given algebraic
data and the specified local branches.
\end{thm}
\begin{proof}
Apply Corollary~\ref{algcor} to the forms $X_1-\alpha_v X_2,X_2$ at
$v\in S$, with $n=2$ and $\eps$ replaced by $\eps/2$. The first of
these forms contributes precisely $a_v(r)$ to the proximity sum at
$[r:1]$, and the second contributes a nonnegative quantity. Thus the
points on any sequence giving an accumulation vector as in the theorem
are, for large height, among the finitely many families $r=G_e$ from
Section~\ref{graph}, defined over a fixed finite normal extension
$K/K_0$.

We can take this extension to be Galois. Indeed, every element of
$(K_0)_v$ that is algebraic over $K_0$ is separable over $K_0$. To see
this, take a uniformizer $t\in K_0$ at $v$, which is a separating
variable for $K_0/k_0$. Differentiation in $t$ on $(K_0)_v$ extends
that on $K_0$, whose kernel is $K_0^p$. If a monic irreducible
polynomial of an element of $(K_0)_v$ had zero derivative with respect
to its indeterminate, differentiation of its coefficients in $t$ would
also give a polynomial vanishing at that element. The latter polynomial
has smaller degree and hence is zero. All its original coefficients
would belong to $K_0^p$, and the original polynomial would be a $p$-th
power, a contradiction.

As in the proof of Theorem~\ref{irrmain}, retain only the functions
$G\in k(X\times X)$ of positive degree $d_G$ in the second variable
which are invariant under the diagonal action of $\operatorname{Gal}(K/K_0)$.
For each $v\in S$ let $w_v$ be the chosen place above it and put
$e_v=e(w_v/v)$. Fix a residue class of the Frobenius index modulo the
least common multiple of the degrees of the $w_v$. Lemma~\ref{spec}
gives integers $b_v,c_v$ such that, on this progression,
\[
 w_v(G_e)=b_v q^e+O(1),\qquad
 w_v(G_e-\alpha_v)=c_v q^e+O(1).
\]
Here we have used $d_G>0$ so that $G$ and $G-\alpha_v(P)$ are nonzero.
By \eqref{lift} the height downstairs is
$d_Gq^e/\rho+O(q^{e/2})$. Thus the corresponding accumulation vector
has $v$-th coordinate
\[
 \frac{\rho(\deg_{k_0}v)}{e_vd_G}
       \bigl(c_v-\min\{0,b_v\}\bigr).
\]
There are finitely many such vectors and they can be computed as in
Remark~\ref{effectivegraph}. Retaining those with coordinate sum
strictly greater than $2+\eps$ gives exactly the set in the statement:
by descent each retained family lies in $K_0$ for all sufficiently large
indices, and the displayed asymptotics show that it realizes the
corresponding accumulation vector. Conversely any sequence giving one
of the required accumulation vectors has a subsequence from a single
family and a single residue class.
\end{proof}

We give one further consequence of the height-shell formulation of the
subspace theorem. Unlike Theorem~\ref{multi}, it holds in arbitrary
transcendence degree.
\begin{cor}\label{curveapp}
In the setting of Theorem~\ref{main} or Corollary~\ref{algcor}, let
$C\subseteq\PP^{n-1}_K$ be a geometrically integral projective curve
not contained in a hyperplane. The number of points of $C(K)$ of
logarithmic height at most $B$ satisfying \eqref{ineq} is
$O(\log(2+B))$. For rational $\eps$ the implied constant is effective and the points
can be computed for rational $B$.
\end{cor}
\begin{proof}
By Corollary~\ref{shell} each interval of logarithmic heights
$[2^j,2^{j+1}]$ has an effective cover by at most a fixed number of
hyperplanes, each of which meets $C$ in at most $\deg C$ geometric
points, by B\'ezout's theorem. The same argument works after the
extension of scalars in Corollary~\ref{algcor}, since a geometrically
integral curve spanning projective space continues to do so after
extension of scalars. Summing over the relevant intervals and adding
the finitely many points of height less than $1$ proves the assertion.
The intersection schemes can be computed and their rational points
and the inequality tested over the given fields for rational $\eps$.
\end{proof}

\section*{AI Declaration}
What a bizarre world we live in! I first began thinking about this question in late 2009, although incipient fatherhood and a somewhat debauched lifestyle conspired to prevent me from throwing my entire being into it. I returned to the question a few years later, then a few years after that, and once more during the pandemic. Each time I got stuck at the same point. I then saw a YouTube video warning of an imminent AI apocalypse. Realizing that such an event would put a serious crimp in my plans to finish this article, I decided to revisit the problem with the aid of ChatGPT (Astra). Astra was able to solve the problems I was looking at very quickly under my steering, where by ``steering'' I mean I ate a bunch of those miniature cinnamon donuts and watched \emph{Die Hard 2} while Astra told me what it should do.\footnote{It still counts, right?} I assume this is not unlike what basketball players experience when someone dunks on them.

The proofs of the main mathematical results in this paper were obtained by Astra; my role was principally to pose the questions and work on the exposition with the aid of ChatGPT (Sol).

This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program, although it is not intended for formal publication.  The writing of the text was also aided largely by ChatGPT (Sol).
\section*{What am I even doing?}
This problem was a white whale of sorts for me.  I felt this problem was probably somewhat safe, even with the flurry of people producing endless results, because it was something that, as far as I knew, had never been conjectured publicly. But I also knew there were conjectures where positive characteristic analogues of Schmidt Subspace Theorem would be very useful and it's not a stretch to think that an AI much smarter than myself would realize this when investigating these things.  So I decided to put this on hexagon and let's see what happens.  I made some attempt to clean up the text but admittedly not enough.  I intend to spend more time now and produce a cleaner version for arXiv.  

\end{document}